\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\DeclareMicrotypeSet*[expansion]{ctexp}{encoding={T1}}
\UseMicrotypeSet[expansion]{ctexp}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Carderi-Thom group is reflexively trivial},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026},
  pdfkeywords={Carderi-Thom group, rank metric, reflexive Banach spaces, weakly almost periodic functions, affine actions, metric ultraproducts, continuous rings}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}

\numberwithin{equation}{section}
\crefname{construction}{Construction}{Constructions}
\Crefname{construction}{Construction}{Constructions}

\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\WAP}{\mathrm{WAP}}
\newcommand{\cconv}{\overline{\operatorname{conv}}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\eps}{\varepsilon}
\newcommand{\Ext}{\textstyle\bigwedge}

\title[The Carderi--Thom group is reflexively trivial]{The Carderi--Thom
group is reflexively trivial}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2, December 22, 2026}

\begin{document}

\begin{abstract}
Let $A(q)$ be the group of Carderi and Thom: the completion, for the
normalized rank metric, of the union of the groups $\SL_{2^n}(\F_q)$ under the
embeddings $g\mapsto\operatorname{diag}(g,g)$.  We show that every strongly
continuous representation of $A(q)$ by bounded invertible operators on a real
or complex reflexive Banach space is trivial, that every continuous weakly
almost periodic function on $A(q)$ is constant, and that every continuous
affine isometric action of $A(q)$ on a real or complex reflexive Banach space
fixes every point.  This answers a question of Carderi and Thom.  The statement
on representations also holds for the metric ultraproducts, for the
normalized rank, of the groups $\GL_{n_\alpha}(F_\alpha)$ over arbitrary
fields $F_\alpha$ with $n_\alpha\to\infty$ along the ultrafilter.  The proof
combines an order gadget built from creation and annihilation operators on
exterior algebras, a variant of one used by Lupini for conjugation-invariant
weakly almost periodic functions, with an averaging over corner subgroups that
makes the matrix coefficients of an arbitrary representation invariant under
one-sided multiplication.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{The group of Carderi and Thom}
Let $q$ be a prime power.  Carderi and Thom~\cite{CT} consider the groups
$\SL_{2^n}(\F_q)$, $n\ge0$, with the embeddings $g\mapsto
\operatorname{diag}(g,g)$ and the normalized rank metric
\[
  d(g,h)=2^{-n}\rank(g-h)\qquad(g,h\in\SL_{2^n}(\F_q)).
\]
The metric is bi-invariant and compatible with the embeddings, and the
completion $A(q)$ of the union of the groups $\SL_{2^n}(\F_q)$ is a Polish
group.  Carderi and Thom proved that $A(q)$ has no nontrivial strongly
continuous unitary representation, that it is extremely amenable, that its
centre is $\F_q^\times$ with a topologically simple quotient, and that it
contains every countable amenable group as a discrete subgroup, and the free
group of rank two when $q$ is odd~\cite[Theorem, p.~258]{CT}.  Among their
questions is whether $A(q)$ has nontrivial (isometric) representations on
reflexive Banach spaces~\cite[p.~260]{CT}.

A \emph{representation} of a topological group $G$ on a real or complex
Banach space $E$ is a homomorphism $\pi$ from $G$ to the group of bounded
invertible operators on $E$ that is strongly continuous: $g\mapsto\pi(g)v$ is
continuous for every $v\in E$.  No bound on $\sup_g\|\pi(g)\|$ is assumed.
The representation is \emph{trivial} if $\pi(g)=1$ for every $g\in G$.  A
bounded continuous function $f$ on $G$ is \emph{weakly almost periodic} if its
right translates $R_gf(x)=f(xg)$, $g\in G$, form a relatively weakly compact
subset of the Banach space $C_b(G)$ of bounded continuous functions with the
supremum norm.  An \emph{affine isometric action} of $G$ on $E$ is a
homomorphism $\alpha$ from $G$ to the group of bijections of $E$ of the form
$x\mapsto Tx+b$, with $T$ a linear isometry of $E$ onto itself and $b\in E$;
it is \emph{continuous} if $g\mapsto\alpha(g)x$ is continuous for every
$x\in E$.

\begin{theorem}\label{thm:main}
Let $q$ be a prime power.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every strongly continuous representation of $A(q)$ by bounded invertible
operators on a real or complex reflexive Banach space is trivial.
\item Every continuous weakly almost periodic function on $A(q)$ is constant.
\item Every continuous affine isometric action of $A(q)$ on a real or complex
reflexive Banach space is trivial: every point of the space is fixed by every
element of $A(q)$.
\end{enumerate}
\end{theorem}

Following Megrelishvili~\cite[\S6]{MegOPIT}, call a topological group
\emph{reflexively trivial} if each of its strongly continuous representations
by linear isometries on reflexive Banach spaces is trivial; the group
$H_+[0,1]$ of orientation-preserving homeomorphisms of $[0,1]$, with the
compact-open topology, is reflexively trivial~\cite[Theorem~3.1,
p.~360]{Meg01} (see also~\cite[Fact~6.2(1)]{MegOPIT}), a fact Carderi and
Thom recall before posing their question~\cite[p.~259]{CT}.
By part~(1), $A(q)$ is reflexively trivial.  Since Hilbert
spaces are reflexive, part~(1) contains the theorem of Carderi and Thom that
$A(q)$ has no nontrivial strongly continuous unitary representation.  By \Cref{lem:convention} below, \Cref{thm:main} holds
equally for the completion defined with the embeddings $g\mapsto g\otimes
1_{\F_q^2}$ in place of $g\mapsto 1_{\F_q^2}\otimes g=\operatorname{diag}(g,g)$, and by
\Cref{lem:slgl} the group $A(q)$ is also the completion of the union of the
groups $\GL_{2^n}(\F_q)$.

The second theorem concerns metric ultraproducts.  Let $(F_\alpha)_{\alpha\in
I}$ be fields, $(n_\alpha)_{\alpha\in I}$ positive integers and $\U$ an
ultrafilter on $I$ with $\lim_\U n_\alpha=\infty$.  On the product
$\prod_\alpha\GL_{n_\alpha}(F_\alpha)$ put
\[
  d\bigl((g_\alpha),(h_\alpha)\bigr)=\lim_\U\, n_\alpha^{-1}\rank(g_\alpha-h_\alpha).
\]
The elements at distance zero from the identity form a normal subgroup, and
the quotient $G_\U$ is a group with a bi-invariant metric, again denoted $d$
(\Cref{sec:ultra}).

\begin{theorem}\label{thm:ultra}
Every strongly continuous representation of $G_\U$ by bounded invertible
operators on a real or complex reflexive Banach space is trivial.
\end{theorem}

\subsection{Relation to earlier work}
Part~(1) of \Cref{thm:main} answers the question of Carderi and
Thom~\cite[p.~260]{CT}.  The question for general reflexive spaces is stated
as open in~\cite{LupiniCT} and in~\cite{LupiniRigidity}.
For Banach spaces satisfying a structural condition, Lupini showed that the
unit group of a nondiscrete irreducible continuous ring, and so $A(q)$ and
$G_\U$, has only trivial strongly continuous representations: it suffices
that the space be indecomposable, or have no unconditional basic sequence, or
that the quotient of its algebra of bounded operators by the ideal of strictly
singular operators satisfy a nonzero polynomial
identity~\cite[Theorem~5.1 and the paragraph after its
proof]{LupiniRigidity}.  Such spaces need not be reflexive; on reflexive
spaces, \Cref{thm:main}\textup{(1)} and \Cref{thm:ultra} need no condition of
this kind.
For uniformly curved
spaces, a class that contains the Hilbert spaces, the spaces $L_p$ with
$1<p<\infty$ and the Schatten classes, Lupini proved part~(1) and the
triviality of continuous affine actions, with a different
method~\cite[Theorem~1.4]{LupiniCT}.  He also proved that every affine action
of the unit group of a nondiscrete irreducible continuous ring, such as
$A(q)$, by affine homeomorphisms of a reflexive space has a fixed point, with
no continuity assumption~\cite[Theorem~1.6]{LupiniCT}; what part~(3) adds is
that the linear part of a continuous affine isometric action is trivial and its
translation part is zero, so that every point is fixed.  Every strongly
continuous representation of $A(q)$ is in fact uniformly bounded, by the
Bergman property of Schneider~\cite[Theorem~4.2(c)]{SchneiderBergman};
see~\cite[Lemma~10.3]{LupiniCT}.

Lupini showed that weakly almost periodic functions of the rank length, that
is, of the form $g\mapsto\varphi(d(g,1))$ with $d$ the rank metric, on the
unit group of a nondiscrete irreducible continuous ring are constant, and
that conjugation-invariant weakly almost periodic functions take the value
$f(1)$ at every element $1+n$ with $n^2=0$~\cite[Theorem~5.2]{LupiniRigidity}.
Part~(2) of \Cref{thm:main} applies to all weakly almost periodic functions on
$A(q)$.  By results of Shtern~\cite{Shtern}, in a weaker form, and of
Megrelishvili~\cite[Theorems~4.6 and~5.1]{MegrelishviliFlows}, the
real-valued weakly almost periodic functions on a topological group are
exactly the matrix coefficients of its strongly continuous isometric
representations on real reflexive Banach spaces, so part~(2) is equivalent to the
case of isometric representations in part~(1) (a function is weakly almost
periodic, or constant, exactly when its real and imaginary parts are, and a
representation on a complex reflexive space is one on the underlying real
space, which is reflexive by the paragraph after the proof of
\Cref{thm:main}(3)); we prove part~(2) directly.

The groups $G_\U$ are unit groups of nondiscrete irreducible continuous rings
(see~\cite[\S1]{LupiniRigidity}).  For Hilbert spaces, \Cref{thm:ultra} is
therefore contained in the theorem of Schneider and
Thom~\cite[Theorem~1.1]{SchneiderThom}
that such unit groups have no nontrivial strongly continuous unitary
representation; for uniformly curved spaces and fields $F_\alpha$ of one
positive characteristic it is contained in~\cite[Theorem~1.5]{LupiniCT}, since
$G_\U$ is then the unit group of the ultraproduct ring, a nondiscrete
irreducible continuous ring of that characteristic~\cite[\S1]{LupiniRigidity}.

\subsection{Method}
The proof has two ingredients.  The first is an \emph{order gadget}
(\Cref{sec:gadget}).  On the exterior algebra of $\F^m$ let $P_i$ be the
contraction by the $i$-th dual basis vector and $Q_j$ the exterior
multiplication by $e_1+\dots+e_j$.  These satisfy $P_iQ_j+Q_jP_i=[i\le j]$,
and the block matrices
\[
  L_{ij}=\begin{pmatrix}1&0&P_i\\0&1&Q_j\\Q_j&P_i&0\end{pmatrix}\oplus 1
\]
are invertible for $i\le j$ and have normalized rank exactly $3/4$ for $i>j$.
Each $L_{ij}$ is the sum of a matrix depending only on $i$ and a matrix
depending only on $j$.  This forces a bounded function on a rectangular
corner of matrices to be constant if it is continuous at $0$ for the
normalized rank, is invariant under left multiplication by the invertible
matrices of the target, and satisfies the double-limit condition of
Grothendieck's criterion~\cite{Grothendieck} (\Cref{lem:rank}).
The gadget is a variant of the one Lupini uses in the
proof of~\cite[Theorem~5.2]{LupiniRigidity}: a block pair of the same
$3\times3$ shape, reduced by a Schur complement, with the double-limit
criterion, a contraction of the rank by the factor $2/3$, and continuity at
the identity.  There it is applied to functions of the rank length and to
conjugation-invariant functions.

The second ingredient, which is the new step, produces such one-sided
invariance from an arbitrary representation (\Cref{sec:fixed}).  Write the
space as the sum of a small block and its complement, let $H$ be the group of
invertible operators of the small block, and let $N_\pm$ be the two corner
subgroups.  Averaging over $H$ gives a projection $\Pi_H$ onto the $H$-fixed
vectors, and for an $H$-fixed vector $\xi$ and a functional $\ell$ the
function $X\mapsto\ell(\Pi_H\pi(n_+(X))\xi)$ on the upper corner is invariant
under left multiplication by $H$ and satisfies the double-limit condition.  So
it is constant, and a second averaging shows that $\xi$ is fixed by $N_+$, and
likewise by $N_-$.  Since $H$, $N_+$ and $N_-$ generate a dense subgroup,
every $H$-fixed vector is fixed by the whole group, and letting the small
block shrink proves \Cref{thm:main}(1).  The argument uses only weak
compactness of orbits, so it applies to the closed span of the translates of a
weakly almost periodic function, which gives part~(2); part~(3) follows from
part~(1).  For ultraproducts the averaging is done with the invariant mean on
weakly almost periodic functions given by the Ryll-Nardzewski fixed point
theorem~\cite{RyllNardzewski} (\Cref{lem:mean}), the gadget is packed into the image of a corner matrix, and a bounded generation
argument replaces density.

\subsection{Organization}
\Cref{sec:group} recalls the group $A(q)$ and introduces its corner subgroups.
\Cref{sec:gadget} constructs the order gadget, and \Cref{sec:ranklemma} proves
the one-sided rank lemma.  \Cref{sec:fixed} proves parts (1) and (3) of
\Cref{thm:main}, \Cref{sec:wap} proves part (2), and \Cref{sec:ultra} proves
\Cref{thm:ultra}.

Version~2 writes out the proof of the existence of the invariant mean on
weakly almost periodic functions (\Cref{lem:mean}) and of two standard
facts used in the text (that a complex reflexive space is reflexive as a
real space, and that the weakly almost periodic functions on a discrete
group form a closed subspace of the bounded functions), and gives exact references for several cited
results; no theorem changes.

\section{The group \texorpdfstring{$A(q)$}{A(q)} and its corner subgroups}
\label{sec:group}

\subsection{Normalized rank}
Let $F$ be a field.  For $n\ge0$ put $V^{(n)}=(F^2)^{\otimes n}$, a space of
dimension $2^n$ (with $V^{(0)}=F$), and identify $V^{(n+1)}=F^2\otimes
V^{(n)}$, the new factor on the left.  Let $\iota\colon\End(V^{(n)})\to
\End(V^{(n+1)})$ be $x\mapsto 1_{F^2}\otimes x$.  In the tensor basis of
$V^{(n)}$, ordered lexicographically, $\iota(x)=\operatorname{diag}(x,x)$.  Let
$R_0$ be the direct limit of the algebras $\End(V^{(n)})$ along $\iota$, and
for $x\in\End(V^{(n)})$ put $\rk(x)=2^{-n}\rank(x)$.  Since
$\rank(1_{F^2}\otimes x)=2\rank(x)$, this defines a function
$\rk\colon R_0\to[0,1]$.  We use four elementary facts about ranks of linear
maps between finite-dimensional spaces: $\rank(x+y)\le\rank x+\rank y$;
$\rank(uxv)=\rank x$ for invertible $u,v$; $\rank(x)=0$ only for $x=0$; and
$\rank(T\otimes X)=\rank(T)\rank(X)$ (write $T$ and $X$ as products of
invertible maps and idempotent diagonal matrices).

Let $\GL_\infty(F)\subseteq R_0$ be the union of the groups $\GL(V^{(n)})$
and $\SL_\infty(F)$ the union of the groups $\SL(V^{(n)})$.  The formula
$d(g,h)=\rk(g-h)$ defines a metric on $\GL_\infty(F)$, and it is bi-invariant.
Hence $d(gh,g'h')\le d(g,g')+d(h,h')$ and $d(g^{-1},h^{-1})=d(g,h)$, so
multiplication and inversion are uniformly continuous and extend to the
completion of any subgroup, which becomes a topological group with a complete
bi-invariant metric.

\begin{definition}[{\cite{CT}}]\label{def:Aq}
For a prime power $q$, $A(q)$ is the completion of $(\SL_\infty(\F_q),d)$.
\end{definition}

Identifying $\GL(V^{(n)})$ with $\GL_{2^n}(\F_q)$ through the tensor basis,
this is the group of the introduction.  It is a Polish group, since
$\SL_\infty(\F_q)$ is countable.

\begin{lemma}\label{lem:slgl}
Every element of $\GL_\infty(\F_q)$ is a limit of elements of
$\SL_\infty(\F_q)$.  Consequently the inclusion
$\SL_\infty(\F_q)\subseteq\GL_\infty(\F_q)$ extends to an isometric
isomorphism of topological groups from $A(q)$ onto the completion of
$(\GL_\infty(\F_q),d)$.
\end{lemma}

\begin{proof}
Let $g\in\GL(V^{(n)})$ and $\delta=\det g$.  For $k\ge0$ the image
$\iota^k(g)=1\otimes g$ of $g$ in $\GL(V^{(n+k)})$ has determinant
$\delta^{2^k}$.  Let $t_k\in\GL(V^{(n+k)})$ be diagonal in the tensor basis,
with one diagonal entry $\delta^{-2^k}$ and all others $1$.  Then
$t_k\iota^k(g)\in\SL(V^{(n+k)})$ and
$d(t_k\iota^k(g),g)=\rk\bigl((t_k-1)\iota^k(g)\bigr)\le2^{-(n+k)}$, which
tends to zero.  So $\SL_\infty(\F_q)$ is dense in $\GL_\infty(\F_q)$, and the
isometric inclusion extends to an isometric bijection between the
completions.  It is a homomorphism, because it is one on a dense subgroup and
the group operations are continuous.
\end{proof}

From now on we regard $\GL_\infty(\F_q)$ as a dense subgroup of $A(q)$.
Carderi and Thom identify $A(q)$ with the unit group of the rank completion of
$R_0$~\cite[p.~258]{CT}, which also gives \Cref{lem:slgl}.

\begin{lemma}\label{lem:convention}
Let $A'(q)$ be the completion, for the same metric, of the union of the
groups $\SL(V^{(n)})$ along the embeddings $\iota'(x)=x\otimes 1_{F^2}$, where
now $V^{(n+1)}=V^{(n)}\otimes F^2$.  Then $A'(q)$ and $A(q)$ are isometrically
isomorphic topological groups.  In particular \Cref{thm:main} holds for
$A'(q)$.
\end{lemma}

\begin{proof}
Let $\rho_n\in\GL(V^{(n)})$ reverse the order of the tensor factors,
$\rho_n(x_1\otimes\dots\otimes x_n)=x_n\otimes\dots\otimes x_1$.  For $x\in
F^2$ and $y\in V^{(n)}$ we have $\rho_{n+1}(x\otimes y)=\rho_n(y)\otimes x$,
and hence $\rho_{n+1}(1\otimes g)\rho_{n+1}^{-1}=(\rho_ng\rho_n^{-1})\otimes 1$
for $g\in\End(V^{(n)})$.  So the maps $g\mapsto\rho_ng\rho_n^{-1}$ are
compatible with $\iota$ and $\iota'$.  They preserve rank and determinant, so
they define an isometric isomorphism between the two unions of special linear
groups, and it extends to the completions as in the proof of
\Cref{lem:slgl}.  The three statements of \Cref{thm:main} are invariant under
isomorphisms of topological groups.
\end{proof}

\subsection{Blocks and corner subgroups}
\label{subsec:blocks}
Fix an integer $b\ge1$ and put $D=2^b$.  Let $u_1,\dots,u_D$ be the tensor
basis of $V^{(b)}=F^D$.  For $n\ge b$ write
$V^{(n)}=V^{(n-b)}\otimes V^{(b)}$ and put
\[
  V_k(n)=V^{(n-b)}\otimes Fu_k\quad(1\le k\le D),\qquad
  V_{\ge2}(n)=V_2(n)\oplus\dots\oplus V_D(n).
\]
Then $V^{(n)}=V_1(n)\oplus V_{\ge2}(n)$, $\dim V_1(n)=2^{n-b}$, and
$V_k(n+1)=F^2\otimes V_k(n)$, so the blocks are compatible with the
embeddings.  With respect to $V^{(n)}=V_1(n)\oplus V_{\ge2}(n)$ let
\[
  h(\gamma)=\begin{pmatrix}\gamma&0\\0&1\end{pmatrix},\qquad
  n_+(X)=\begin{pmatrix}1&X\\0&1\end{pmatrix},\qquad
  n_-(Y)=\begin{pmatrix}1&0\\Y&1\end{pmatrix},
\]
for $\gamma\in\GL(V_1(n))$, $X\in\Hom(V_{\ge2}(n),V_1(n))$ and
$Y\in\Hom(V_1(n),V_{\ge2}(n))$, and let $H_n$, $N_{+,n}$ and $N_{-,n}$ be the
groups of these matrices.

\begin{lemma}\label{lem:corners}
Let $n\ge b$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\iota(h(\gamma))=h(1\otimes\gamma)$, $\iota(n_+(X))=n_+(1\otimes X)$
and $\iota(n_-(Y))=n_-(1\otimes Y)$.
\item $n_\pm(X)n_\pm(X')=n_\pm(X+X')$, $h(\gamma)n_+(X)h(\gamma)^{-1}=n_+(\gamma
X)$ and $h(\gamma)n_-(Y)h(\gamma)^{-1}=n_-(Y\gamma^{-1})$.
\item $d(n_+(X),1)=2^{-n}\rank X$ and $d(n_-(Y),1)=2^{-n}\rank Y$.
\item $d(c,1)\le 2^{-b}$ for every $c\in H_nN_{+,n}\cup H_nN_{-,n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds because $V_k(n+1)=F^2\otimes V_k(n)$, and (b) and (c) are direct
computations.  For (d), $h(\gamma)n_+(X)-1=\bigl(\begin{smallmatrix}\gamma-1&
\gamma X\\0&0\end{smallmatrix}\bigr)$ has image in $V_1(n)$ and
$h(\gamma)n_-(Y)-1=\bigl(\begin{smallmatrix}\gamma-1&0\\Y&0\end{smallmatrix}
\bigr)$ vanishes on $V_{\ge2}(n)$, so both have rank at most
$\dim V_1(n)=2^{n-b}$.
\end{proof}

By (a), the groups $H_n$, $N_{\pm,n}$ and $H_nN_{\pm,n}$ increase with $n$
inside $\GL_\infty(F)$; by (b), $H_n$ normalizes $N_{\pm,n}$, so $H_nN_{\pm,n}$
is a group.  Put
\[
  H=\bigcup_{n\ge b}H_n,\qquad N_\pm=\bigcup_{n\ge b}N_{\pm,n},\qquad
  C_\pm=HN_\pm=\bigcup_{n\ge b}H_nN_{\pm,n}.
\]
For $F=\F_q$ these are increasing unions of finite groups.  Let $M_+$ be the
union of the groups $\Hom(V_{\ge2}(n),V_1(n))$, $n\ge b$, along $X\mapsto
1\otimes X$, and $M_-$ the union of the groups $\Hom(V_1(n),V_{\ge2}(n))$.
Put $\rk(X)=2^{-n}\rank X$ for $X$ at stage $n$.  By (b), $n_\pm\colon M_\pm\to
N_\pm$ are isomorphisms of groups, and $H$ acts on $M_+$ and on $M_-$ by
\[
  h(\gamma)\cdot X=\gamma X,\qquad h(\gamma)\cdot Y=Y\gamma^{-1},
\]
computed at any common stage, so that $h\,n_\pm(X)\,h^{-1}=n_\pm(h\cdot X)$
and, by (c), $d(n_\pm(X),1)=\rk(X)$.

\begin{lemma}\label{lem:generation}
For $n\ge b$ the group $\GL(V^{(n)})$ is generated by $H_n\cup N_{+,n}\cup
N_{-,n}$.  Hence $H\cup N_+\cup N_-$ generates $\GL_\infty(F)$, and for
$F=\F_q$ it generates a dense subgroup of $A(q)$.
\end{lemma}

\begin{proof}
Take a basis of $V^{(n)}$ that is the union of a basis of $V_1(n)$ and a
basis of $V_{\ge2}(n)$; both are nonempty because $D\ge2$.  For basis indices
$k\ne l$ and $s\in F$ let $t_{kl}(s)=1+sE_{kl}$.  If $k,l$ both index $V_1(n)$
then $t_{kl}(s)\in H_n$; if $k$ indexes $V_1(n)$ and $l$ indexes
$V_{\ge2}(n)$ then $t_{kl}(s)\in N_{+,n}$; in the opposite case
$t_{kl}(s)\in N_{-,n}$.  If $k\ne l$ both index $V_{\ge2}(n)$, choose an
index $p$ of $V_1(n)$; then
\[
  t_{kp}(s)\,t_{pl}(1)\,t_{kp}(-s)\,t_{pl}(-1)=t_{kl}(s).
\]
The elementary transvections generate $\SL(V^{(n)})$, and $H_n$ contains the
diagonal matrices with one entry $\delta\in F^\times$ at an index of $V_1(n)$
and all others $1$, so all determinants occur.  The rest follows from
\Cref{lem:slgl}.
\end{proof}

\section{The order gadget}
\label{sec:gadget}

Let $F$ be any field.  For $m\ge0$ let $\Lambda_m=\Ext(F^m)$ be the exterior
algebra on the basis $e_1,\dots,e_m$, of dimension $2^m$.  Since
$\Lambda_{m+1}=\Lambda_m\oplus(\Lambda_m\wedge e_{m+1})$, we identify
$\Lambda_{m+1}=F^2\otimes\Lambda_m$ by $\epsilon_0\otimes w\mapsto w$ and
$\epsilon_1\otimes w\mapsto w\wedge e_{m+1}$, where $\epsilon_0,\epsilon_1$ is
the basis of $F^2$.  For $1\le i\le m$ let $P_i$ be the contraction by the
dual basis vector $e_i^*$,
\[
  P_i(w_1\wedge\dots\wedge w_k)=\sum_{s=1}^k(-1)^{s-1}e_i^*(w_s)\,
  w_1\wedge\dots\wedge\widehat{w_s}\wedge\dots\wedge w_k,
\]
and for $1\le j\le m$ let $Q_j(w)=v_j\wedge w$ with $v_j=e_1+\dots+e_j$.

\begin{lemma}\label{lem:car}
Let $1\le i,j\le m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P_iQ_j+Q_jP_i=[i\le j]\cdot1$ on $\Lambda_m$, where $[i\le j]$ is $1$
if $i\le j$ and $0$ otherwise.
\item Under $\Lambda_{m+1}=F^2\otimes\Lambda_m$, the operators $P_i$ and $Q_j$
of $\Lambda_{m+1}$ are $1\otimes P_i$ and $1\otimes Q_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The defining formula gives $P_i(v\wedge w)=e_i^*(v)\,w-v\wedge P_i(w)$
for $v\in F^m$ and $w\in\Lambda_m$.  With $v=v_j$ this reads
$P_iQ_jw=[i\le j]\,w-Q_jP_iw$.  No division occurs, so this holds in every
characteristic.  (b) For $w\in\Lambda_m$ of degree $k$ the formula gives
$P_i(w\wedge e_{m+1})=P_i(w)\wedge e_{m+1}+(-1)^ke_i^*(e_{m+1})\,w=P_i(w)\wedge
e_{m+1}$, and $Q_j(w\wedge e_{m+1})=Q_j(w)\wedge e_{m+1}$; on
$\Lambda_m\subseteq\Lambda_{m+1}$ both operators are those of $\Lambda_m$.
\end{proof}

For $m\ge0$ put $W_m=F^4\otimes\Lambda_m=\Lambda_m^{\oplus4}$, of dimension
$2^{m+2}$.  For $1\le i,j\le m$ define, as $4\times4$ block matrices over
$\End(\Lambda_m)$,
\[
  A_i=\begin{pmatrix}1&0&P_i&0\\0&1&0&0\\0&P_i&0&0\\0&0&0&1\end{pmatrix},\quad
  B_j=\begin{pmatrix}0&0&0&0\\0&0&Q_j&0\\Q_j&0&0&0\\0&0&0&0\end{pmatrix},\quad
  L_{ij}=A_i+B_j=\begin{pmatrix}1&0&P_i&0\\0&1&Q_j&0\\Q_j&P_i&0&0\\0&0&0&1
  \end{pmatrix}.
\]

\begin{lemma}\label{lem:gadgetrank}
If $i\le j$ then $L_{ij}$ is invertible.  If $i>j$ then $\rank
L_{ij}=3\cdot2^m=\tfrac34\dim W_m$.
\end{lemma}

\begin{proof}
Write the upper left $3\times3$ block of $L_{ij}$ as
$L'=\bigl(\begin{smallmatrix}1&\Gamma\\R&0\end{smallmatrix}\bigr)$, with $1$ the
identity of $\Lambda_m^{\oplus2}$, $\Gamma=\bigl(\begin{smallmatrix}P_i\\Q_j
\end{smallmatrix}\bigr)$ and $R=(Q_j\ \ P_i)$.  Then
\[
  \begin{pmatrix}1&0\\-R&1\end{pmatrix}L'\begin{pmatrix}1&-\Gamma\\0&1\end{pmatrix}
  =\begin{pmatrix}1&0\\0&-R\Gamma\end{pmatrix},
\]
and $R\Gamma=Q_jP_i+P_iQ_j=[i\le j]\cdot1$ by \Cref{lem:car}(a).  The outer factors
are invertible, so $\rank L'=2\cdot2^m+[i\le j]\,2^m$, and the last diagonal
block of $L_{ij}$ adds $2^m$.
\end{proof}

\begin{construction}\label{con:model}
We place all the matrices $A_i$, $B_j$ in one direct-limit model.  Let
$\sigma_m\colon F^2\otimes W_m\to W_{m+1}$ be the isomorphism
\[
  F^2\otimes F^4\otimes\Lambda_m\longrightarrow F^4\otimes F^2\otimes\Lambda_m
  =F^4\otimes\Lambda_{m+1}
\]
that interchanges the first two tensor factors.  A block matrix
$T=\sum_{a,c}E_{ac}\otimes t_{ac}$ with entries $t_{ac}\in\{0,1,P_i,Q_j\}$
has, by \Cref{lem:car}(b), its level-$(m+1)$ version equal to
$\sum_{a,c}E_{ac}\otimes1_{F^2}\otimes t_{ac}^{(m)}$, where $t_{ac}^{(m)}$ is the
level-$m$ entry, and so
$\sigma_m^{-1}T^{(m+1)}\sigma_m=1_{F^2}\otimes T^{(m)}$.  Fix a linear
isomorphism $\theta_0\colon V^{(2)}\to W_0=F^4$ and define
$\theta_{m+1}=\sigma_m\circ(1_{F^2}\otimes\theta_m)\colon V^{(m+3)}=F^2\otimes
V^{(m+2)}\to W_{m+1}$.  For $m\ge i$ put
$\hat a_i^{(m)}=\theta_m^{-1}A_i^{(m)}\theta_m\in\End(V^{(m+2)})$.  Then
\[
  \hat a_i^{(m+1)}=(1\otimes\theta_m)^{-1}\sigma_m^{-1}A_i^{(m+1)}\sigma_m
  (1\otimes\theta_m)=1\otimes\hat a_i^{(m)}=\iota\bigl(\hat a_i^{(m)}\bigr),
\]
so the $\hat a_i^{(m)}$, $m\ge i$, define one element $\hat a_i\in R_0$.  In
the same way $B_j$ and $L_{ij}$ define $\hat b_j$ and $\hat l_{ij}=\hat
a_i+\hat b_j$ in $R_0$.  By \Cref{lem:gadgetrank}, $\hat l_{ij}^{(m)}$ is
invertible for every $m\ge\max(i,j)$ if $i\le j$, and $\rk(\hat l_{ij})=3/4$
if $i>j$.
\end{construction}

For $T\in\End(V^{(k)})$ and $X\in\Hom(V_{\ge2}(n),V_1(n))$ the map $T\otimes
X$ lies in $\Hom(V^{(k)}\otimes V_{\ge2}(n),V^{(k)}\otimes
V_1(n))=\Hom(V_{\ge2}(n+k),V_1(n+k))$, since $V^{(n+k)}=V^{(k)}\otimes
V^{(n)}$ with the new factors on the left.  As $(1\otimes T)\otimes
X=1\otimes(T\otimes X)$, the element $T\otimes X$ of $M_+$ depends only on the
class of $T$ in $R_0$, once the stage $n$ of $X$ is fixed.  The same holds for
$M_-$.

\begin{lemma}\label{lem:gadget}
Let $F$ be a field and $b\ge1$, and let $M_\pm$, $H$ be as in
\Cref{subsec:blocks}.  For every $X\in M_+$ with $\rk(X)=r>0$ there are
sequences $(X_i)_{i\ge1}$, $(Y_j)_{j\ge1}$ in $M_+$ such that $X_i+Y_j\in
H\cdot X$ whenever $i\le j$ and $\rk(X_i+Y_j)=\tfrac34 r$ whenever $i>j$.
The same holds for $M_-$.
\end{lemma}

\begin{proof}
Fix a stage $n$ at which $X$ is represented, and put $X_i=\hat a_i\otimes X$
and $Y_j=\hat b_j\otimes X$.  Let $i,j\ge1$ and $m\ge\max(i,j)$, and work at
stage $n+m+2$.  Then
\[
  X_i+Y_j=\hat l_{ij}^{(m)}\otimes X=\bigl(\hat l_{ij}^{(m)}\otimes
  1_{V_1(n)}\bigr)\bigl(1_{V^{(m+2)}}\otimes X\bigr).
\]
If $i\le j$, then $\gamma=\hat l_{ij}^{(m)}\otimes1_{V_1(n)}$ is invertible on
$V^{(m+2)}\otimes V_1(n)=V_1(n+m+2)$, and $1\otimes X$ represents $X$, so
$X_i+Y_j=h(\gamma)\cdot X$.  If $i>j$, then
$\rank(\hat l_{ij}^{(m)}\otimes X)=3\cdot2^m\rank X$, and dividing by
$2^{n+m+2}$ gives $\rk(X_i+Y_j)=\tfrac34\rk(X)$.

For $Y\in M_-$ put $Y_i'=\hat a_i\otimes Y$ and $Y_j''=\hat b_j\otimes Y$.
Now $\hat l_{ij}^{(m)}\otimes Y=(1\otimes Y)(\hat l_{ij}^{(m)}\otimes
1_{V_1(n)})=(1\otimes Y)\gamma=h(\gamma^{-1})\cdot Y$ for $i\le j$, and the
rank computation is the same.
\end{proof}

\section{The one-sided rank lemma}
\label{sec:ranklemma}

We use the following abstract form; the scalars $\K$ are $\R$ or $\C$.  Say
that sequences $(X_i)$, $(Y_j)$ and a bounded function $f$ satisfy the
\emph{double-limit condition} if
\[
  \lim_{i\to\infty}\lim_{j\to\infty}f(X_i+Y_j)=
  \lim_{j\to\infty}\lim_{i\to\infty}f(X_i+Y_j)
\]
whenever both iterated limits exist.  This is the condition in Grothendieck's
double-limit criterion~\cite{Grothendieck}; see~\cite[Theorem~5.2 and
Proposition~5.3]{Jolissaint} for a statement of the criterion for bounded continuous functions on a
topological group.

\begin{lemma}\label{lem:rank}
Let $M$ be an abelian group, $\rk\colon M\to[0,\infty)$ a function and
$\Gamma$ a set of maps $M\to M$.  Assume the \emph{gadget condition}: for
every $X\in M$ with $\rk(X)>0$ there are sequences $(X_i)_{i\ge1}$,
$(Y_j)_{j\ge1}$ in $M$ with $X_i+Y_j\in\{\gamma(X):\gamma\in\Gamma\}$ whenever
$i\le j$ and $\rk(X_i+Y_j)\le\tfrac34\rk(X)$ whenever $i>j$.  Let
$f\colon M\to\K$ be a bounded function such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f(\gamma(X))=f(X)$ for all $\gamma\in\Gamma$ and $X\in M$;
\item $f(Y)\to f(0)$ as $\rk(Y)\to0$;
\item all sequences $(X_i)$, $(Y_j)$ in $M$ satisfy the double-limit condition
with $f$.
\end{enumerate}
Then $f$ is constant.
\end{lemma}

\begin{proof}
For $\rho\ge0$ let $\omega(\rho)=\sup\{|f(Y)-f(0)|:Y\in M,\ \rk(Y)\le\rho\}$, which
is finite since $f$ is bounded, and nondecreasing in $\rho$.  By (b),
$\omega(\rho)\to0$ as $\rho\to0$; in particular $f(Y)=f(0)$ when $\rk(Y)=0$.

Let $X\in M$ with $r=\rk(X)>0$, and take $(X_i)$, $(Y_j)$ from the gadget
condition.  The numbers $f(X_i+Y_j)$ are bounded, so by a diagonal argument
there is a subsequence $(i_k)$ such that $c_j=\lim_kf(X_{i_k}+Y_j)$ exists
for every $j$, and then a subsequence $(j_l)$ such that $c=\lim_lc_{j_l}$
exists.  For fixed $k$ we have $j_l\ge i_k$ for large $l$, and then
$f(X_{i_k}+Y_{j_l})=f(X)$ by (a); so $\lim_k\lim_lf(X_{i_k}+Y_{j_l})=f(X)$.
On the other side $\lim_l\lim_kf(X_{i_k}+Y_{j_l})=\lim_lc_{j_l}=c$.  By (c),
applied to the sequences $(X_{i_k})_k$ and $(Y_{j_l})_l$, $f(X)=c$.  For each
$j$ and all $k$ with $i_k>j$ we have $\rk(X_{i_k}+Y_j)\le\tfrac34r$, so
$|c_j-f(0)|\le \omega(\tfrac34r)$, and hence $|f(X)-f(0)|=|c-f(0)|\le
\omega(\tfrac34r)$.

Since $\omega$ is nondecreasing, this gives $\omega(\rho)\le \omega(\tfrac34\rho)$ for every
$\rho>0$, so $\omega(\rho)\le \omega((\tfrac34)^k\rho)$ for every $k$, and letting
$k\to\infty$ gives $\omega(\rho)=0$.  So $f=f(0)$ on $M$.
\end{proof}

For $M=M_\pm$ as in \Cref{subsec:blocks} and $\Gamma=\{X\mapsto h\cdot X:h\in
H\}$, the gadget condition holds by \Cref{lem:gadget}.  On the full-rank side
of the array the elements $X_i+Y_j$ lie in one orbit of one-sided
multiplications, which is why condition (a) asks for invariance under $H$
alone and not under conjugation.

\section{Fixed vectors}
\label{sec:fixed}

Throughout this section $E$ is a real or complex Banach space and $\pi$ a
representation of a topological group $G$ on $E$ in the sense of the
introduction.  We write $E^S$ for the vectors fixed by $\pi(s)$ for all $s$ in
a subset $S\subseteq G$; it is a closed subspace, and $E^S=E^{\overline{S}}$ by
strong continuity.  For $x\in E$ and $S\subseteq G$, $\cconv\,\pi(S)x$ is the
closed convex hull of $\{\pi(s)x:s\in S\}$; by Mazur's theorem it is also
weakly closed.  We use the classical theorems of Banach space theory (the
uniform boundedness principle, the theorems of Banach--Alaoglu,
Eberlein--\v{S}mulian, Gantmacher, Krein--\v{S}mulian and Kakutani, Mazur's theorem and the
Hahn--Banach theorem) as in~\cite{Megginson}.
The next two lemmas are standard; we include the short proofs.

\begin{lemma}\label{lem:localbound}
If $G$ is metrizable, with metric $d$, there are $\rho>0$ and $K\ge1$ such
that $\|\pi(g)\|\le K$ whenever $d(g,1)<\rho$.
\end{lemma}

\begin{proof}
Otherwise there are $g_k$ with $d(g_k,1)<1/k$ and $\|\pi(g_k)\|>k$.  Then
$g_k\to1$, so $\pi(g_k)v\to v$ and $\sup_k\|\pi(g_k)v\|<\infty$ for every
$v\in E$, and the uniform boundedness principle gives
$\sup_k\|\pi(g_k)\|<\infty$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:average}
Let $C=\bigcup_nC_n$ be an increasing union of finite subgroups of $G$.
Suppose that $\|\pi(c)\|\le K$ for all $c\in C$ and that $\pi(C)x$ is
relatively weakly compact for every $x\in E$.  Then there is a bounded
operator $\Pi_C$ on $E$ with $\|\Pi_C\|\le K$ such that
\begin{equation}\label{eq:proj}
  \pi(c)\Pi_C=\Pi_C=\Pi_C\pi(c)\quad(c\in C)\qquad\text{and}\qquad
  \Pi_Cx\in\cconv\,\pi(C)x\quad(x\in E).
\end{equation}
In particular $\Pi_C$ is a projection onto $E^C$.
\end{lemma}

\begin{proof}
Let $\mathcal A_n=|C_n|^{-1}\sum_{c\in C_n}\pi(c)$.  For $x\in E$ the set
$W_x=\cconv\,\pi(C)x$ is weakly compact by the Krein--\v{S}mulian theorem, and
it contains $\mathcal A_nx$ for every $n$.  By Tychonoff's theorem the product
$\prod_{x\in E}W_x$, each factor with its weak topology, is compact, so the
sequence $(\mathcal A_nx)_{x\in E}$ has a cluster point $(\Pi_Cx)_{x\in E}$.
The conditions $y_{x+x'}=y_x+y_{x'}$ and $y_{tx}=ty_x$ define closed subsets
of the product that contain every $(\mathcal A_nx)_x$, so $\Pi_C$ is linear,
and $\|\Pi_Cx\|\le K\|x\|$ because the closed ball of radius $K\|x\|$ is weakly
closed.  Let $c\in C_k$.  For $n\ge k$ we have $cC_n=C_n=C_nc$, so
$\pi(c)\mathcal A_n=\mathcal A_n=\mathcal A_n\pi(c)$.  The conditions
$\pi(c)y_x=y_x$ and $y_{\pi(c)x}=y_x$ for all $x$ define closed subsets of the
product, since $\pi(c)$ is weakly continuous, and these contain
$(\mathcal A_nx)_x$ for all $n\ge k$; they therefore contain the cluster point.
This proves~\eqref{eq:proj}, and $\Pi_Cx\in W_x$ by construction.  The first
identity shows that $\Pi_C$ maps into $E^C$, and the second part
of~\eqref{eq:proj} shows that $\Pi_Cx=x$ for $x\in E^C$.
\end{proof}

When $E$ is reflexive, a bounded set is relatively weakly compact, so the
second hypothesis of \Cref{lem:average} follows from the first.

\begin{proposition}\label{prop:fixed}
Let $H$ be a subgroup of $G$ and $N_+,N_-$ subgroups normalized by $H$, and put
$C_\pm=HN_\pm$.  Assume:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H\cup N_+\cup N_-$ generates a dense subgroup of $G$;
\item for each $C\in\{H,C_+,C_-\}$ there is a bounded operator $\Pi_C$
satisfying~\eqref{eq:proj};
\item $K=\sup\{\|\pi(c)\|:c\in C_+\cup C_-\}$ is finite, and $\pi(N_\pm)x$ is
relatively weakly compact for every $x\in E$;
\item for each sign there are an abelian group $M_\pm$, a function
$\rk_\pm\colon M_\pm\to[0,\infty)$, a surjective homomorphism
$n_\pm\colon M_\pm\to N_\pm$ with $n_\pm(Y)\to1$ in $G$ as $\rk_\pm(Y)\to0$,
and an action $(h,X)\mapsto h\cdot X$ of $H$ on $M_\pm$ with $h\,n_\pm(X)\,
h^{-1}=n_\pm(h\cdot X)$, such that $M_\pm$, $\rk_\pm$ and $\Gamma_\pm=\{X\mapsto
h\cdot X:h\in H\}$ satisfy the gadget condition of \Cref{lem:rank}.
\end{enumerate}
Then $E^H\subseteq E^G$.
\end{proposition}

\begin{proof}
Let $\xi\in E^H$.  By~\eqref{eq:proj} for $H$, $\Pi_H\xi\in\cconv\,\pi(H)\xi=
\{\xi\}$.

\emph{Step 1: $\Pi_H\pi(n)\xi=\xi$ for every $n\in N_+$.}  Fix $\ell\in E^*$ and
define $f\colon M_+\to\K$ by $f(X)=\ell\bigl(\Pi_H\pi(n_+(X))\xi\bigr)$.  It is
bounded by $\|\ell\|\,\|\Pi_H\|\,K\|\xi\|$.  For $h\in H$,
\[
  f(h\cdot X)=\ell\bigl(\Pi_H\pi(h)\pi(n_+(X))\pi(h)^{-1}\xi\bigr)
  =\ell\bigl(\Pi_H\pi(n_+(X))\xi\bigr)=f(X),
\]
since $\pi(h)^{-1}\xi=\xi$ and $\Pi_H\pi(h)=\Pi_H$.  As $\rk_+(Y)\to0$ we have
$n_+(Y)\to1$, hence $\pi(n_+(Y))\xi\to\xi$ and $f(Y)\to\ell(\Pi_H\xi)=f(0)$.  For
the double-limit condition let $(X_i)$, $(Y_j)$ be sequences in $M_+$ for
which both iterated limits exist.  Since $n_+$ is a homomorphism,
\[
  f(X_i+Y_j)=\varphi_i(v_j),\qquad\varphi_i=\ell\circ \Pi_H\circ\pi(n_+(X_i))
  \in E^*,\quad v_j=\pi(n_+(Y_j))\xi.
\]
The functionals satisfy $\|\varphi_i\|\le\|\ell\|\,\|\Pi_H\|\,K$, so by the
Banach--Alaoglu theorem the sequence $(\varphi_i)$ has a weak$^*$ cluster point
$\varphi$.  The vectors $v_j$ lie in the relatively weakly compact set
$\pi(N_+)\xi$, so by the Eberlein--\v{S}mulian theorem a subsequence
$(v_{j_l})$ converges weakly to some $v\in E$.  For fixed $j$ the limit
$\lim_i\varphi_i(v_j)$ exists and therefore equals $\varphi(v_j)$, and
$\lim_j\varphi(v_j)=\lim_l\varphi(v_{j_l})=\varphi(v)$.  For fixed $i$,
$\lim_j\varphi_i(v_j)=\lim_l\varphi_i(v_{j_l})=\varphi_i(v)$, and
$\lim_i\varphi_i(v)=\varphi(v)$.  So both iterated limits equal $\varphi(v)$.
This is the easy half of Grothendieck's criterion~\cite{Grothendieck}.  By
\Cref{lem:rank}, $f$ is constant, equal to $f(0)=\ell(\xi)$.  As $\ell$ is
arbitrary, the Hahn--Banach theorem gives $\Pi_H\pi(n_+(X))\xi=\xi$ for all
$X$, and $n_+$ is surjective.

\emph{Step 2: $\xi\in E^{N_+}$.}  By~\eqref{eq:proj} for $C_+$,
$\Pi_{C_+}\xi\in\cconv\{\pi(h)\pi(n)\xi:h\in H,\ n\in N_+\}$.  The bounded
operator $\Pi_H$ maps this set into
$\cconv\{\Pi_H\pi(h)\pi(n)\xi\}=\cconv\{\Pi_H\pi(n)\xi\}=\{\xi\}$, by
$\Pi_H\pi(h)=\Pi_H$ and Step~1.  So $\Pi_H\Pi_{C_+}\xi=\xi$.  But $\Pi_{C_+}\xi\in
E^{C_+}\subseteq E^H$, on which $\Pi_H$ is the identity.  Hence
$\Pi_{C_+}\xi=\xi$, and $\xi\in E^{C_+}\subseteq E^{N_+}$.

\emph{Step 3.}  The same argument with $M_-$, $n_-$ and $C_-$ gives $\xi\in
E^{N_-}$.  So $\xi$ is fixed by the subgroup generated by $H\cup N_+\cup N_-$,
which is dense by (i), and hence by $G$.
\end{proof}

\begin{proposition}\label{prop:criterion}
Let $\pi$ be a representation of $A(q)$ on a real or complex Banach space
$E$.  Suppose that there is $\rho>0$ such that $\{\pi(g)x:d(g,1)\le\rho\}$ is
relatively weakly compact for every $x\in E$.  Then $\pi$ is trivial.
\end{proposition}

\begin{proof}
Take $\rho_1$ and $K$ from \Cref{lem:localbound}, and let $b_0\ge1$ satisfy
$2^{-b_0}<\min(\rho,\rho_1)$.  For $b\ge b_0$ let $H^{(b)}$, $N_\pm^{(b)}$,
$C_\pm^{(b)}$ and $M_\pm^{(b)}$ be the groups of \Cref{subsec:blocks} for
$F=\F_q$.  We check the hypotheses of \Cref{prop:fixed}.  (i) is
\Cref{lem:generation}.  The groups $H^{(b)}$ and $C_\pm^{(b)}$ are increasing
unions of finite groups and lie in the closed ball of radius $2^{-b}$ about
$1$ (\Cref{lem:corners}(d)), so $\|\pi(c)\|\le K$ on them and their orbits are
relatively weakly compact; (ii) follows from \Cref{lem:average}, and (iii)
holds.  For (iv) take $M_\pm^{(b)}$ with $\rk$, $n_\pm$ and the action of
\Cref{subsec:blocks}; $d(n_\pm(Y),1)=\rk(Y)$, and the gadget condition is
\Cref{lem:gadget}.  So $E^{H^{(b)}}\subseteq E^{A(q)}$.

Let $v\in E$.  By~\eqref{eq:proj},
$\Pi_{H^{(b)}}v-v\in\cconv\{\pi(h)v-v:h\in H^{(b)}\}$, so
\[
  \|\Pi_{H^{(b)}}v-v\|\le\sup\{\|\pi(g)v-v\|:d(g,1)\le2^{-b}\},
\]
which tends to $0$ as $b\to\infty$ because $g\mapsto\pi(g)v$ is continuous at
$1$.  Since $\Pi_{H^{(b)}}v\in E^{H^{(b)}}\subseteq E^{A(q)}$ and $E^{A(q)}$ is
closed, $v\in E^{A(q)}$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}(1)]
Let $E$ be reflexive and take $\rho_1$, $K$ from \Cref{lem:localbound}.  For
$x\in E$ the set $\{\pi(g)x:d(g,1)\le\rho_1/2\}$ is bounded by $K\|x\|$, hence
relatively weakly compact.  Apply \Cref{prop:criterion}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}(3)]
Let $\alpha$ be a continuous affine isometric action of $A(q)$ on a reflexive
space $E$ over $\K$, and write $\alpha(g)x=\pi(g)x+b(g)$.  Comparing
$\alpha(gh)x$ with $\alpha(g)\alpha(h)x$ at $x$ and at $0$ gives
$\pi(gh)=\pi(g)\pi(h)$ and $b(gh)=\pi(g)b(h)+b(g)$.  The maps $g\mapsto
b(g)=\alpha(g)0$ and $g\mapsto\pi(g)x=\alpha(g)x-\alpha(g)0$ are continuous.
On $E\oplus\K$ with the norm $\|(x,t)\|=\|x\|+|t|$, which is reflexive, put
\[
  \tilde\pi(g)(x,t)=\bigl(\pi(g)x+t\,b(g),\,t\bigr).
\]
Then $\tilde\pi(g)$ is bounded, $\tilde\pi(gh)=\tilde\pi(g)\tilde\pi(h)$ by the
two identities, $\tilde\pi(g)$ is invertible with inverse $\tilde\pi(g^{-1})$,
and $g\mapsto\tilde\pi(g)(x,t)$ is continuous.  By part~(1), $\tilde\pi$ is
trivial: $\pi(g)=1$ (take $t=0$) and $b(g)=0$ (take $x=0$, $t=1$), so
$\alpha(g)$ is the identity for every $g$.  (The argument uses only that each
$\pi(g)$ is bounded, not that it is isometric.)
\end{proof}

For a complex Banach space $E$ write $E_\R$ for $E$ regarded as a real Banach
space, with the same norm.  The map $\Phi_E\colon\varphi\mapsto
\operatorname{Re}\varphi$ is a real-linear isometric bijection from $E^*$,
regarded as a real space, onto $(E_\R)^*$.  Indeed $|\operatorname{Re}
\varphi(x)|\le|\varphi(x)|$, and choosing $|\theta|=1$ with
$\theta\varphi(x)=|\varphi(x)|$ gives $\operatorname{Re}\varphi(\theta x)=
|\varphi(x)|$ with $\|\theta x\|=\|x\|$, so $\|\operatorname{Re}\varphi\|=
\|\varphi\|$; and for $\psi\in(E_\R)^*$ the functional
$\varphi(x)=\psi(x)-i\psi(ix)$ is complex linear, bounded, and has
$\operatorname{Re}\varphi=\psi$, while $\operatorname{Re}\varphi=0$ forces
$\varphi(x)=\operatorname{Re}\varphi(x)-i\operatorname{Re}\varphi(ix)=0$.
Consequently a complex reflexive space $E$ is reflexive as a real space:
let
$F\in(E_\R)^{**}$.  Then $F\circ\Phi_E$ is a bounded real-linear functional
on $E^*$, so by the same fact applied to the complex space $E^*$ there is
$\Psi\in E^{**}$ with $\operatorname{Re}\Psi=F\circ\Phi_E$.  By reflexivity
$\Psi(\varphi)=\varphi(x)$ for some $x\in E$ and all $\varphi\in E^*$, hence
$F(\operatorname{Re}\varphi)=\operatorname{Re}\varphi(x)$ for all
$\varphi$, and since $\Phi_E$ is onto, $F(\psi)=\psi(x)$ for all
$\psi\in(E_\R)^*$: $F$ is the image of $x$ under the canonical embedding of
$E_\R$.  So part~(3) also applies to continuous actions on a complex
reflexive space by real-affine isometries, which are continuous affine
isometric actions on the real reflexive space $E_\R$.

\section{Weakly almost periodic functions}
\label{sec:wap}

We prove \Cref{thm:main}(2) by applying \Cref{prop:criterion} to the
translation representation on the closed span of the translates of a weakly
almost periodic function.  We do not use reflexivity of this space; what the
argument of \Cref{sec:fixed} needs is that orbits are relatively weakly
compact.

\begin{lemma}[Grothendieck]\label{lem:groth}
Let $A$ be a subset of a Banach space $E$ such that for every $\eps>0$ there
is a weakly compact set $W_\eps\subseteq E$ with $A\subseteq W_\eps+\eps B_E$,
where $B_E$ is the closed unit ball.  Then $A$ is relatively weakly compact.
\end{lemma}

\begin{proof}
Let $J\colon E\to E^{**}$ be the canonical embedding and $A'$ the weak$^*$
closure of $J(A)$.  The set $J(W_\eps)+\eps B_{E^{**}}$ is weak$^*$ compact,
as a sum of two weak$^*$ compact sets (Banach--Alaoglu), and contains $J(A)$;
so it contains $A'$.  Hence every point of $A'$ lies within $\eps$ of $J(E)$
for every $\eps>0$, and since $J(E)$ is norm closed, $A'\subseteq J(E)$.  The
set $A$ is bounded, because $A\subseteq W_1+B_E$, so $A'$ is weak$^*$
compact.  On $J(E)$ the weak$^*$ topology is the image of the weak topology
of $E$, so $J^{-1}(A')$ is a weakly compact set containing $A$.
\end{proof}

Let $G$ be a topological group and $f\in C_b(G)$ weakly almost periodic.  Let
$\mathcal O=\{R_gf:g\in G\}$, let $K_f$ be its weak closure, which is weakly
compact, and let $E_f$ be the closed linear span of $\mathcal O$ in $C_b(G)$.
Since $E_f$ is weakly closed (Mazur), $K_f\subseteq E_f$, and by the
Hahn--Banach theorem the weak topology of $E_f$ is the one induced from
$C_b(G)$; so weak compactness in $E_f$ and in $C_b(G)$ agree.
Since $R_gR_h=R_{gh}$ and $R_g$ is a linear isometry of $C_b(G)$ that maps
$\mathcal O$ onto itself, each $R_g$ restricts to an invertible isometry of
$E_f$, with inverse $R_{g^{-1}}$.

\begin{lemma}\label{lem:waporbits}
For every $u\in E_f$ the orbit $\{R_gu:g\in G\}$ is relatively weakly compact.
\end{lemma}

\begin{proof}
If $u=\sum_{k=1}^Na_kR_{g_k}f$, then $R_gu=\sum_ka_kR_{gg_k}f$, so the orbit
lies in $W_u=a_1K_f+\dots+a_NK_f$, which is weakly compact as the image of
$K_f^N$ under a weakly continuous map.  A general $u\in E_f$ is within $\eps$
of such a combination $u'$, and since each $R_g$ is an isometry, the orbit of
$u$ lies in $W_{u'}+\eps B_{E_f}$.  Apply \Cref{lem:groth} in $E_f$.
\end{proof}

The next lemma is standard; we include the short proof.

\begin{lemma}\label{lem:wapcont}
If $G$ is a Polish group, then $g\mapsto R_gu$ is norm continuous for every
$u\in E_f$.  So $g\mapsto R_g|_{E_f}$ is a representation of $G$ on $E_f$ by
invertible isometries.
\end{lemma}

\begin{proof}
On $K_f$ the topology of pointwise convergence on $G$ is Hausdorff and coarser
than the weak topology, since the evaluations $u\mapsto u(x)$ are continuous
linear functionals; as $K_f$ is weakly compact, the two topologies agree on
it.  For each $x$ the map $g\mapsto R_gf(x)=f(xg)$ is continuous, so $g\mapsto
R_gf$ is continuous for the pointwise topology, hence weakly continuous.

Let $Q\subseteq G$ be countable and dense.  By weak continuity $\mathcal O$
lies in the weak closure of the linear span of $\{R_gf:g\in Q\}$, which by
Mazur's theorem is its norm closure.  So $E_f$ is the closed linear span of a
countable set and is separable.

Let $\eps>0$ and let $(u_k)$ be dense in $E_f$.  The closed balls
$\bar B(u_k,\eps)$ cover $E_f$.  They are convex and norm closed, hence weakly
closed, so the sets $Z_k=\{g\in G:R_gf\in\bar B(u_k,\eps)\}$ are closed in $G$
by weak continuity, and they cover $G$.  Since $G$ is completely metrizable,
the Baire category theorem gives $k$ and a nonempty open set $O\subseteq Z_k$.
Fix $g_0\in O$.  For $h$ in the neighbourhood $g_0^{-1}O$ of $1$,
\[
  \|R_hf-f\|=\|R_{g_0}R_hf-R_{g_0}f\|=\|R_{g_0h}f-R_{g_0}f\|\le2\eps.
\]
So $g\mapsto R_gf$ is norm continuous at $1$, and everywhere because
$\|R_{g'}f-R_gf\|=\|R_{g^{-1}g'}f-f\|$.  The same holds for finite linear
combinations of translates of $f$, and, since each $R_g$ is an isometry, for
their norm limits.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}(2)]
Let $f$ be a continuous weakly almost periodic function on $A(q)$, which is a
Polish group.  By \Cref{lem:waporbits,lem:wapcont}, $\pi(g)=R_g|_{E_f}$ is a
representation of $A(q)$ on $E_f$ in which every orbit is relatively weakly
compact.  By \Cref{prop:criterion} it is trivial.  In particular $R_gf=f$,
so $f(g)=R_gf(1)=f(1)$ for every $g$.

If weak almost periodicity is defined with the left translates $L_gf(x)=
f(gx)$ instead, put $\check f(x)=f(x^{-1})$.  Then $R_g\check
f=(L_{g^{-1}}f)\check{}$, and $u\mapsto\check u$ is a linear isometry of
$C_b(G)$, hence weakly continuous; so $\check f$ is weakly almost periodic in
our sense, hence constant, and so is $f$.
\end{proof}

\section{Ultraproducts}
\label{sec:ultra}

\subsection{Setting}
Let $(F_\alpha)_{\alpha\in I}$, $(n_\alpha)_{\alpha\in I}$ and $\U$ be as in
the introduction, and $\widetilde G=\prod_\alpha\GL_{n_\alpha}(F_\alpha)$.  For
$g,h\in\widetilde G$ the limit $d(g,h)=\lim_\U n_\alpha^{-1}\rank(g_\alpha-
h_\alpha)$ exists in $[0,1]$; $d$ is a bi-invariant pseudometric, so
$\{g:d(g,1)=0\}$ is a normal subgroup.  The quotient $G_\U$ carries the
induced bi-invariant metric $d$ and, as in \Cref{sec:group}, is a topological
group.  We write $[g_\alpha]$ for the class of $(g_\alpha)$, and say that a
property holds for $\U$-almost every $\alpha$ if the set of $\alpha$ where it
holds belongs to $\U$.

Fix an integer $D\ge2$.  Write $n_\alpha=Dk_\alpha+s_\alpha$ with $0\le
s_\alpha<D$; then $k_\alpha\ge1$ for $\U$-almost every $\alpha$, and on the
remaining $\U$-null set of indices all choices below are arbitrary and affect
no class.  Decompose $F_\alpha^{n_\alpha}=B_1\oplus\dots\oplus B_D\oplus S$,
where $B_t$ is spanned by the coordinates $(t-1)k_\alpha+1,\dots,tk_\alpha$ and
$S$ by the last $s_\alpha$ coordinates (we suppress $\alpha$ from the
notation).  Put $B=B_1\oplus\dots\oplus B_D$ and $B_{\ge2}=B_2\oplus\dots\oplus
B_D$, and identify each $B_t$ with $F_\alpha^{k_\alpha}$ by its coordinates.
With respect to $F_\alpha^{n_\alpha}=B_1\oplus(B_{\ge2}\oplus S)$ let
\[
  H=\Bigl\{\Bigl[\begin{pmatrix}\gamma_\alpha&0\\0&1\end{pmatrix}\Bigr]\Bigr\},\quad
  N_+=\Bigl\{\Bigl[\begin{pmatrix}1&X_\alpha\\0&1\end{pmatrix}\Bigr]\Bigr\},\quad
  N_-=\Bigl\{\Bigl[\begin{pmatrix}1&0\\Y_\alpha&1\end{pmatrix}\Bigr]\Bigr\},
\]
with $\gamma_\alpha\in\GL(B_1)$, $X_\alpha\in\Hom(B_{\ge2}\oplus S,B_1)$
vanishing on $S$, and $Y_\alpha\in\Hom(B_1,B_{\ge2}\oplus S)$ with image in
$B_{\ge2}$.  These are subgroups of $G_\U$, $H$ normalizes $N_\pm$, and as in
\Cref{lem:corners}(d) every element of $C_\pm=HN_\pm$ is at distance at most
$1/D$ from $1$, since $k_\alpha\le n_\alpha/D$.

Let $M_+$ be the quotient of $\prod_\alpha\Hom(B_{\ge2},B_1)$ by the subgroup
of families with $\lim_\U n_\alpha^{-1}\rank X_\alpha=0$, with
$\rk([X_\alpha])=\lim_\U n_\alpha^{-1}\rank X_\alpha$, and define $M_-$ in the
same way from $\Hom(B_1,B_{\ge2})$.  The maps $n_\pm$ given by the matrices
above are surjective homomorphisms $M_\pm\to N_\pm$ with
$d(n_\pm(X),1)=\rk(X)$, and $H$ acts by $[\gamma_\alpha]\cdot[X_\alpha]=
[\gamma_\alpha X_\alpha]$ on $M_+$ and $[\gamma_\alpha]\cdot[Y_\alpha]=
[Y_\alpha\gamma_\alpha^{-1}]$ on $M_-$, so that $h\,n_\pm(X)\,h^{-1}=
n_\pm(h\cdot X)$.  These maps are well defined on classes, since
$\rank(\gamma X)=\rank X$, $\rank((\gamma-\gamma')X)\le\rank(\gamma-\gamma')$,
$\rank(Y\gamma^{-1}-Y\gamma'^{-1})\le\rank(\gamma-\gamma')$ and
$\rank(n_\pm(X)-1)=\rank X$ for every index $\alpha$, so that families whose
normalized ranks tend to $0$ along $\U$ are sent to such families.

\subsection{Generation}

\begin{lemma}\label{lem:residue}
Every element of $G_\U$ is the class of a family $(g_\alpha)$ such that, for
$\U$-almost every $\alpha$, $g_\alpha$ preserves $B$ and is the identity on
$S$.
\end{lemma}

\begin{proof}
Let $g\in\GL_n(F)$ with $n=Dk+s$, and write
$g=\bigl(\begin{smallmatrix}g_0&r\\b&e\end{smallmatrix}\bigr)$ with respect to
$B\oplus S$.  The matrix
$\bigl(\begin{smallmatrix}0&r\\b&e\end{smallmatrix}\bigr)$ has rank at most
$2s$, so $\rank g_0\ge n-2s$ and, since $\dim B=n-s$, $\dim\ker g_0\le s$.  Choose a complement
$Z$ of $\ker g_0$ and a complement $C'$ of $\im g_0$ in $B$, an isomorphism
$J\colon\ker g_0\to C'$, and let $p$ be the projection of $B$ onto $\ker g_0$
along $Z$.  Then $g_0'=g_0+Jp$ is injective on $B$ (if $g_0z+Jw=0$ with $z\in
Z$, $w\in\ker g_0$, both terms vanish), hence invertible, and $\rank(g_0'-g_0)
\le s$.  Put $g'=\operatorname{diag}(g_0',1_S)$.  Then $\rank(g-g')\le
s+\rank r+\rank b+\rank(e-1)\le4s$, and $4s_\alpha/n_\alpha\le4D/n_\alpha\to0$
along $\U$.
\end{proof}

\begin{lemma}\label{lem:blockrow}
Let $B_1$ and $U_2,\dots,U_N$ be finite-dimensional, $A_1\in\End(B_1)$ and
$A_s\in\Hom(U_s,B_1)$ with $\im A_1+\sum_{s\ge2}\im A_s=B_1$.  Then there are
$X_s\in\Hom(B_1,U_s)$ such that $A_1+\sum_{s\ge2}A_sX_s$ is invertible.
\end{lemma}

\begin{proof}
Put $W=\sum_{s\ge2}\im A_s$ and choose $C'\subseteq W$ complementary to
$\im A_1\cap W$ in $W$; then $\im A_1\oplus C'=B_1$, so $\dim
C'=\dim\ker A_1$.  Choose a complement $Z$ of $\ker A_1$, let $p$ be the
projection onto $\ker A_1$ along $Z$, and let $J\colon\ker A_1\to C'$ be an
isomorphism.  Since $C'\subseteq W$, there is a linear map
$\Lambda=(\Lambda_s)\colon C'\to\bigoplus_{s\ge2}U_s$ with
$\sum_sA_s\Lambda_s=1_{C'}$.  Put $X_s=\Lambda_sJp$.  Then
$A_1+\sum_sA_sX_s=A_1+Jp$ maps $Z$ isomorphically onto $\im A_1$ and $\ker
A_1$ isomorphically onto $C'$, so it is invertible.
\end{proof}

\begin{lemma}\label{lem:boundedgen}
Let $F$ be a field, $k\ge1$, $B=B_1\oplus\dots\oplus B_D$ with $B_t=F^k$, and
let $H^B$, $N_\pm^B\subseteq\GL(B)$ be the groups of matrices
$\bigl(\begin{smallmatrix}\gamma&0\\0&1\end{smallmatrix}\bigr)$,
$\bigl(\begin{smallmatrix}1&X\\0&1\end{smallmatrix}\bigr)$,
$\bigl(\begin{smallmatrix}1&0\\Y&1\end{smallmatrix}\bigr)$ with respect to
$B=B_1\oplus B_{\ge2}$.  There is a sequence $\tau_1,\dots,\tau_L$ of symbols
in $\{H,N_+,N_-\}$, with $L=28D-45$ and depending only on $D$, such that every
$g\in\GL(B)$ is a product $w_1\cdots w_L$ with $w_l\in\tau_l^B$ for each $l$.
\end{lemma}

\begin{proof}
For $2\le t\le D$ let $E_{1t}\in\Hom(B_{\ge2},B_1)$ be the identity
$B_t\to B_1$ extended by zero, and $E_{t1}\in\Hom(B_1,B_{\ge2})$ the identity
$B_1\to B_t$.  The elements
\[
  \sigma_t=n_+(E_{1t})\,n_-(-E_{t1})\,n_+(E_{1t}),\qquad
  \sigma_t^{-1}=n_+(-E_{1t})\,n_-(E_{t1})\,n_+(-E_{1t})
\]
act on $B_1\oplus B_t$ by $\bigl(\begin{smallmatrix}0&1\\-1&0
\end{smallmatrix}\bigr)$ and its inverse, and as the identity on the other
blocks.  Put $\sigma_1=1$.  Let
$H^{(t)}$, $N_\pm^{(t)}$ be defined like $H^B$, $N^B_\pm$ with $B_t$ in place
of $B_1$ and $\bigoplus_{s\ne t}B_s$ in place of $B_{\ge2}$.  Since
$\sigma_t$ exchanges $B_1$ and $B_t$ and fixes the other blocks,
$\sigma_tH^B\sigma_t^{-1}=H^{(t)}$ and $\sigma_tN_\pm^B\sigma_t^{-1}=
N_\pm^{(t)}$.  So for $t\ge2$ every element of $H^{(t)}$ or $N_\pm^{(t)}$ is a
product of seven letters, of the types $N_+,N_-,N_+,\tau,N_+,N_-,N_+$ with
$\tau$ the type of the conjugated element.

\emph{Reduction at block $t$.}  Let $1\le t\le D-1$ and let $g\in\GL(B)$ be
the identity on $B_{<t}=\bigoplus_{s<t}B_s$ and preserve $B_{\ge
t}=\bigoplus_{s\ge t}B_s$.  The row of $g|_{B_{\ge t}}$ belonging to $B_t$,
with entries $g_{ts}\in\Hom(B_s,B_t)$, $s\ge t$, is surjective because $g$ is
invertible.  By \Cref{lem:blockrow} there is $x=1+X\in N_-^{(t)}$, with
$X\colon B_t\to B_{>t}$, such that the $(t,t)$ entry $\beta$ of $gx$ is
invertible.  With $Y_s=-(gx)_{st}\beta^{-1}$ and $Z_s=-\beta^{-1}(gx)_{ts}$
for $s>t$, the elements $y=1+Y\in N_-^{(t)}$ and $z=1+Z\in N_+^{(t)}$ satisfy
$y\,gx\,z=h\,g'$, where $h\in H^{(t)}$ acts by $\beta$ on $B_t$ and $g'$ is the
identity on $B_{\le t}$ and preserves $B_{>t}$.  Hence
\[
  g=y^{-1}\,h\,g'\,z^{-1}\,x^{-1},
\]
with $y^{-1},x^{-1}\in N_-^{(t)}$, $h\in H^{(t)}$ and $z^{-1}\in N_+^{(t)}$,
all of them the identity on $B_{<t}$.

Applying the reduction at $t=1,2,\dots,D-1$ writes any $g\in\GL(B)$ as a
nested product whose last factor is the identity on $B_{<D}$, hence lies in
$H^{(D)}$.  At $t=1$ the four letters are of the types $N_-,H,N_+,N_-$; at
each $t$ with $2\le t\le D-1$ the four letters cost $28$ letters; the last
factor costs $7$.  The sequence of types does not depend on $g$, $k$ or $F$,
and its length is $4+28(D-2)+7=28D-45$.  Some letters may equal $1$.
\end{proof}

\begin{lemma}\label{lem:genultra}
Every element of $G_\U$ is a product of $28D-45$ elements of $H\cup N_+\cup
N_-$.  In particular $H\cup N_+\cup N_-$ generates $G_\U$.
\end{lemma}

\begin{proof}
By \Cref{lem:residue} an element of $G_\U$ is a class $[g_\alpha]$ with
$g_\alpha=\operatorname{diag}(g'_\alpha,1_S)$, $g'_\alpha\in\GL(B)$, for
$\U$-almost every $\alpha$.  Write $g'_\alpha=w_{1,\alpha}\cdots w_{L,\alpha}$
by \Cref{lem:boundedgen}, extend each letter by the identity on $S$, and put
$w_l=[w_{l,\alpha}]$, an element of $H$, $N_+$ or $N_-$ according to
$\tau_l$.  Then $[g_\alpha]=w_1\cdots w_L$.  (Even if the sequence of types
depended on $\alpha$, there would be finitely many possible sequences, and
one of them would occur for $\U$-almost every $\alpha$.)
\end{proof}

\subsection{The gadget in the ultraproduct}

\begin{lemma}\label{lem:packing}
$M_+$ and $M_-$, with $\rk$ and the action of $H$, satisfy the gadget
condition of \Cref{lem:rank}, with $\rk(X_i+Y_j)=\tfrac34\rk(X)$ for $i>j$.
\end{lemma}

\begin{proof}
Let $X=[X_\alpha]\in M_+$ with $r=\rk(X)>0$, and $R_\alpha=\rank X_\alpha$.
Then $R_\alpha\ge\tfrac r2n_\alpha$ for $\U$-almost every $\alpha$, so
$R_\alpha\to\infty$ along $\U$.  Where $R_\alpha\ge1$ let
$m_\alpha=\lfloor\tfrac12\log_2R_\alpha\rfloor$, so that
$2^{m_\alpha}\le R_\alpha^{1/2}$ and $m_\alpha\to\infty$ along $\U$, and let
$\kappa_\alpha=\lfloor R_\alpha/2^{m_\alpha+2}\rfloor$.  Decompose
$B_1=\Sigma_\alpha\oplus T_\alpha\oplus Z_\alpha$ with $\Sigma_\alpha\oplus
T_\alpha=\im X_\alpha$, $\dim\Sigma_\alpha=\kappa_\alpha2^{m_\alpha+2}$ and $\dim
T_\alpha<2^{m_\alpha+2}$, and identify $\Sigma_\alpha$ with
$W_{m_\alpha}^{\oplus\kappa_\alpha}$, where $W_m=F_\alpha^4\otimes\Ext(F_\alpha^m)$
as in \Cref{sec:gadget}.  For all $i,j\ge1$ define $A_i$ and $B_j$ on
$W_{m_\alpha}$ as in \Cref{sec:gadget}, with $P_i=0$ if $i>m_\alpha$ and
$Q_j=0$ if $j>m_\alpha$, and put
\[
  \tilde A_i=A_i^{\oplus\kappa_\alpha}\oplus1_{T_\alpha}\oplus1_{Z_\alpha},\qquad
  \tilde B_j=B_j^{\oplus\kappa_\alpha}\oplus0\oplus0\qquad\text{on }B_1,
\]
and $X_i=[\tilde A_iX_\alpha]$, $Y_j=[\tilde B_jX_\alpha]$, elements of
$M_+$.  Fix $i,j$.  For $\U$-almost every $\alpha$ we have $m_\alpha\ge\max(i,j)$,
and then $\tilde A_i+\tilde B_j=\tilde L_{ij}=L_{ij}^{\oplus
\kappa_\alpha}\oplus1\oplus1$ with $L_{ij}$ as in \Cref{lem:gadgetrank}.

If $i\le j$, then $\tilde L_{ij}$ is invertible for these $\alpha$, and with
$\gamma_\alpha=\tilde L_{ij}$ there (and $\gamma_\alpha=1$ elsewhere) we get
$X_i+Y_j=[\gamma_\alpha]\cdot X$.  If $i>j$, then $\tilde L_{ij}(\im
X_\alpha)=L_{ij}^{\oplus\kappa_\alpha}(\Sigma_\alpha)\oplus T_\alpha$, so
\[
  \rank(\tilde L_{ij}X_\alpha)=\tfrac34\dim\Sigma_\alpha+\dim T_\alpha
  =\tfrac34R_\alpha+\tfrac14\dim T_\alpha,
\]
and $\dim T_\alpha<4R_\alpha^{1/2}\le4n_\alpha^{1/2}$.  Dividing by
$n_\alpha$ and taking the limit along $\U$ gives $\rk(X_i+Y_j)=\tfrac34r$.

For $Y=[Y_\alpha]\in M_-$ use instead $R_\alpha=\rank Y_\alpha$, with
$m_\alpha$ and $\kappa_\alpha$ as above, a decomposition
$B_1=\Sigma_\alpha\oplus T_\alpha\oplus Z_\alpha$ with $Z_\alpha=\ker Y_\alpha$
and $\Sigma_\alpha\oplus T_\alpha$ a complement of $Z_\alpha$ with $\dim
\Sigma_\alpha=\kappa_\alpha2^{m_\alpha+2}$ and $\dim T_\alpha<2^{m_\alpha+2}$,
and the elements $[Y_\alpha\tilde A_i]$, $[Y_\alpha\tilde B_j]$.  For $i\le j$,
$Y_\alpha\tilde L_{ij}=[\tilde L_{ij}^{-1}]\cdot Y_\alpha$; for $i>j$,
$\tilde L_{ij}(B_1)=L_{ij}^{\oplus\kappa_\alpha}(\Sigma_\alpha)\oplus T_\alpha\oplus
Z_\alpha$, and $Y_\alpha$ vanishes on $Z_\alpha$ and is injective on
$\Sigma_\alpha\oplus T_\alpha$, so the rank is again $\tfrac34\dim\Sigma_\alpha+\dim
T_\alpha$.
\end{proof}

\subsection{Averaging with the invariant mean}
For a group $C$, regarded as discrete, let $\ell^\infty(C)$ be the bounded
functions on $C$ with the supremum norm, $R_cu(x)=u(xc)$ and $L_cu(x)=u(cx)$.
Let $\WAP(C)$ be the set of $u\in\ell^\infty(C)$ whose right translates form a
relatively weakly compact set.  It is a linear subspace containing the
constants and invariant under all $R_c$ and $L_c$ (since $L_c$ is a linear
isometry commuting with every $R_{c'}$).  It is closed by \Cref{lem:groth}:
if $u$ is in the closure of $\WAP(C)$ and $\eps>0$, choose $u'\in\WAP(C)$
with $\|u-u'\|_\infty\le\eps$; then the right translates of $u$ lie in
$K'+\eps B_{\ell^\infty(C)}$, where $K'$ is the weak closure of the right
translates of $u'$ and $B_{\ell^\infty(C)}$ the closed unit ball.
There is a mean $m$ on the real-valued functions in $\WAP(C)$, that is, a
positive linear functional with $m(1)=1$, such that $m(R_cu)=m(L_cu)=m(u)$
for all $c$ and $u$.  This is classical: it is a consequence of the
Ryll-Nardzewski fixed point theorem~\cite{RyllNardzewski} (see
\cite[Theorem~5.5]{Jolissaint} and de~Leeuw and
Glicksberg~\cite{deLeeuwGlicksberg}).  We include the derivation, in
\Cref{lem:mean} below.  We use the fixed point theorem in the following form,
the case of a Banach space with its norm topology of the theorem
of~\cite{RyllNardzewski} (the form applied in the proof
of~\cite[Theorem~5.5]{Jolissaint}): \emph{let $Q$ be a nonempty weakly compact convex
subset of a real Banach space $X$, and let $\mathcal S$ be a semigroup, under
composition, of maps $Q\to Q$, each the restriction of a bounded linear
operator on $X$, which is noncontracting, that is,
$\inf_{s\in\mathcal S}\|sx-sy\|>0$ whenever $x\ne y$ in $Q$; then there is $x_0\in Q$
with $sx_0=x_0$ for all $s\in\mathcal S$.}  (Bounded linear operators are affine and
weakly continuous.)  We also use Gantmacher's theorem, that a bounded
operator between Banach spaces is weakly compact if and only if its adjoint
is~\cite{Megginson}.  For this, and for the Krein--\v{S}mulian theorem, see
also \cite[Chapter~4, Proposition~3 and Theorem~4]{Zsak}.

Let $V=\ell^\infty_\R(C)$ be the real-valued functions in $\ell^\infty(C)$
and $W=V\cap\WAP(C)$.  If $\K=\C$, the weak topology of $V$ is the one
induced from $\ell^\infty(C)$, and $V$ is weakly closed in $\ell^\infty(C)$:
every element of $V^*$ extends, by the real Hahn--Banach theorem, to a
bounded real-linear functional on $\ell^\infty(C)$, which is the real part of an
element of $\ell^\infty(C)^*$ (see the paragraph after the proof of
\Cref{thm:main}(3)), and $V$ is norm closed and convex, hence weakly closed
by Mazur's theorem.  So for $u\in W$ the right orbit
$O_u=\{R_cu:c\in C\}$ is relatively weakly compact in $V$, for either field.
Note that $R_cR_{c'}=R_{cc'}$, $L_cL_{c'}=L_{c'c}$, and $R_cL_{c'}=L_{c'}R_c$,
since all three sides evaluate at $x$ to $u(xcc')$, $u(c'cx)$ and $u(c'xc)$
respectively; every $R_c$ and $L_c$ is a linear isometry of $V$ fixing the
constants.  For $u\in W$ put
\[
  Q_u=\cconv\{R_cu:c\in C\},\qquad Q'_u=\cconv\{L_cu:c\in C\}\quad
  \text{(closed convex hulls in $V$)}.
\]

\begin{lemma}\label{lem:mean}
\begin{enumerate}
\item[(a)] For $u\in W$ the left orbit $\{L_cu:c\in C\}$ is relatively weakly
compact in $V$.
\item[(b)] For $u\in W$ the sets $Q_u$ and $Q'_u$ are weakly compact and
convex, and each contains a constant function.
\item[(c)] If $s\one\in Q_u$ and $t\one\in Q'_u$ with $s,t\in\R$, then $s=t$.
In particular $Q_u$ contains exactly one constant function; call it
$m(u)\one$.
\item[(d)] $m$ is a mean on $W$ with $m(R_cu)=m(L_cu)=m(u)$ for all $c\in C$
and $u\in W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u\in W$ and let $K_u$ be the weak closure of $O_u$ in $V$, a weakly
compact set.  The set $\Delta=\{ay:a\in[-1,1],\ y\in K_u\}$ is weakly compact, as the
image of $[-1,1]\times K_u$ under the continuous map $(a,y)\mapsto ay$, so
$\cconv\Delta$ is weakly compact by the Krein--\v{S}mulian theorem.  Define
$T\colon\ell^1_\R(C)\to V$ by $Tf=\sum_cf(c)R_cu$, a norm-convergent sum with
$\|Tf\|\le\|f\|_1\|u\|_\infty$.  If $f$ is finitely supported with
$\|f\|_1\le1$, then $Tf=\sum_c|f(c)|\bigl(\pm R_cu\bigr)+
\bigl(1-\|f\|_1\bigr)\cdot0$ lies in $\operatorname{conv}\Delta$, since $0\in\Delta$.
Such $f$ are norm dense in the unit ball of $\ell^1_\R(C)$, $T$ is continuous
and $\cconv\Delta$ is closed, so $T$ maps the unit ball into $\cconv\Delta$: $T$ is
weakly compact.  By Gantmacher's theorem $T^*\colon V^*\to\ell^1_\R(C)^*$ is
weakly compact, where $\ell^1_\R(C)^*=V$ through $\langle g,f\rangle=
\sum_cf(c)g(c)$.  For $x\in C$ let $e_x\in V^*$ be evaluation at $x$, of norm
$1$.  Then $(T^*e_x)(c)=e_x(T\delta_c)=u(xc)=(L_xu)(c)$, so the left orbit
$\{L_xu:x\in C\}$ lies in the image under $T^*$ of the unit ball of $V^*$, and
is relatively weakly compact.

(b) By (a) and the hypothesis, $O_u$ and the left orbit are relatively weakly
compact, so their closed convex hulls $Q_u$ and $Q'_u$, which are weakly closed
by Mazur's theorem, are weakly compact by the Krein--\v{S}mulian theorem.  By
$R_cR_{c'}=R_{cc'}$, each $R_c$ maps $O_u$ into itself, hence, being linear
and norm continuous, maps $Q_u$ into itself; likewise each $L_c$ maps $Q'_u$
into itself.  The maps $R_c|_{Q_u}$ ($c\in C$) form a semigroup under
composition, by $R_cR_{c'}=R_{cc'}$, of restrictions of bounded linear
operators, and it is noncontracting because each $R_c$ is an isometry:
$\|R_cx-R_cy\|=\|x-y\|$.  The fixed point theorem gives $q\in Q_u$ with
$R_cq=q$ for every $c$, that is $q(xc)=q(x)$ for all $x,c$; taking $x=1$,
$q(c)=q(1)$ for all $c$, so $q$ is constant.  The same argument with the
semigroup $\{L_c|_{Q'_u}\}$ (closed under composition by $L_cL_{c'}=L_{c'c}$)
gives a constant function in $Q'_u$.

(c) Let $\eps>0$.  Choose convex combinations $A=\sum_ia_iR_{c_i}$ and
$A'=\sum_jb_jL_{d_j}$ (finitely many terms, $a_i,b_j\ge0$, $\sum_ia_i=
\sum_jb_j=1$) with $\|Au-s\one\|<\eps$ and $\|A'u-t\one\|<\eps$.  These are
operators of norm at most $1$ fixing $\one$, and $AA'=A'A$ because every $R_c$
commutes with every $L_{d}$.  Hence
\[
  |s-t|=\|s\one-t\one\|\le\|A'(s\one-Au)\|+\|A(A'u-t\one)\|<2\eps,
\]
using $A'Au=AA'u$, $A's\one=s\one$ and $At\one=t\one$.  So $s=t$.  If $s\one$ and
$s'\one$ both lie in $Q_u$, then both equal $t$ for the constant $t\one\in Q'_u$
given by (b); so $Q_u$ contains exactly one constant.

(d) If $u\in W$, $c\in C$ and $a\in\R$, then $\{R_{c'}R_cu\}=\{R_{c'c}u\}=O_u$
and $\{R_{c'}(au)\}=aO_u$, so $R_cu$ and $au$ lie in $W$ with $Q_{R_cu}=Q_u$
and $Q_{au}=aQ_u$; hence $m(R_cu)=m(u)$ and $m(au)=am(u)$.  Since $L_c$ is an
invertible linear isometry of $V$ (with inverse $L_{c^{-1}}$) commuting with
every $R_{c'}$, it maps $O_u$ onto $O_{L_cu}$ and $Q_u$ onto $Q_{L_cu}$, so
$L_cu\in W$ and $Q_{L_cu}$ contains $L_c(m(u)\one)=m(u)\one$; hence
$m(L_cu)=m(u)$.  Clearly $Q_\one=\{\one\}$, so $m(\one)=1$.  If $u\ge0$
pointwise, every element of the convex hull of $O_u$ is $\ge0$, and so is
every norm limit of such elements; so $m(u)\ge0$.

Additivity.  Let $u,v\in W$, $s=m(u)$ and $t=m(v)$; then $u+v\in W$, since
$O_{u+v}\subseteq O_u+O_v$ and the sum of two relatively weakly compact sets is
relatively weakly compact.  Let $\eps>0$ and choose a convex combination
$A=\sum_ia_iR_{c_i}$ with $\|Au-s\one\|<\eps$.  Put $w=Av$.  For every $c$,
$R_cw=\sum_ia_iR_{cc_i}v$ lies in the convex hull of $O_v$, so $O_w\subseteq
Q_v$; thus $w\in W$, $Q_w\subseteq Q_v$, and by (c) the constant $m(w)\one\in
Q_w\subseteq Q_v$ equals $t\one$.  Choose a convex combination
$A'=\sum_jb_jR_{d_j}$ with $\|A'w-t\one\|<\eps$.  Then
$A'A=\sum_{i,j}b_ja_iR_{d_jc_i}$, so $A'A(u+v)$ lies in the convex hull of
$O_{u+v}$, and
\[
  \|A'A(u+v)-(s+t)\one\|\le\|A'(Au-s\one)\|+\|A'w-t\one\|<2\eps.
\]
As $\eps$ is arbitrary and $Q_{u+v}$ is closed, $(s+t)\one\in Q_{u+v}$, so
$m(u+v)=s+t$ by (c).  Thus $m$ is linear, positive and normalized: a mean
with the stated invariance.
\end{proof}

Positivity gives $m(u)\le\sup_Cu$ for real $u$.
For complex scalars, $\WAP(C)$ is closed under complex conjugation
(conjugation is a real-linear isometry commuting with every $R_c$, and it is
weakly continuous: for $\varphi\in\ell^\infty(C)^*$ the functional
$\tilde\varphi(u)=\overline{\varphi(\bar u)}$ lies in $\ell^\infty(C)^*$ and
$\varphi(\bar u)=\overline{\tilde\varphi(u)}$), the mean
on the real functions extends by $m(u)=m(\operatorname{Re}u)+i\,
m(\operatorname{Im}u)$, and $m(\bar u)=\overline{m(u)}$, since $m$ is real on
real functions; hence $\operatorname{Re}m(u)=m(\operatorname{Re}u)\le\sup_C
\operatorname{Re}u$, and rotating $u$ gives $|m(u)|\le\|u\|_\infty$.
The next lemma is the standard construction of an invariant projection from
an invariant mean; we include the short proof.

\begin{lemma}\label{lem:meanproj}
Let $C$ be a group and $\pi$ a homomorphism from $C$ to the bounded invertible
operators on a reflexive space $E$ with $\|\pi(c)\|\le K$ for all $c\in C$.
Then there is a bounded operator $\Pi_C$ with $\|\Pi_C\|\le K$
satisfying~\eqref{eq:proj}.
\end{lemma}

\begin{proof}
For $x\in E$ and $\varphi\in E^*$ let $u_{x,\varphi}(c)=\varphi(\pi(c)x)$.
The map $T_\varphi\colon y\mapsto u_{y,\varphi}$ from $E$ to $\ell^\infty(C)$
is bounded and linear, hence weakly continuous, and
$R_{c'}u_{x,\varphi}=T_\varphi(\pi(c')x)$.  The set $\pi(C)x$ is bounded,
hence relatively weakly compact, so $u_{x,\varphi}\in\WAP(C)$.  The functional
$\varphi\mapsto m(u_{x,\varphi})$ is linear and bounded by $K\|x\|\,\|\varphi\|$,
so by reflexivity there is a unique $\Pi_Cx\in E$ with $\varphi(\Pi_Cx)=
m(u_{x,\varphi})$ for all $\varphi$; $\Pi_C$ is linear with $\|\Pi_C\|\le K$.
Since $u_{\pi(c')x,\varphi}=R_{c'}u_{x,\varphi}$, we get $\Pi_C\pi(c')=\Pi_C$.
Since $u_{x,\pi(c')^*\varphi}(c)=\varphi(\pi(c'c)x)=L_{c'}u_{x,\varphi}(c)$, we
get $\varphi(\pi(c')\Pi_Cx)=m(L_{c'}u_{x,\varphi})=\varphi(\Pi_Cx)$, so
$\pi(c')\Pi_C=\Pi_C$.  Finally, if $\Pi_Cx\notin\cconv\,\pi(C)x$, the Hahn--Banach
theorem gives $\varphi\in E^*$ and $s\in\R$ with $\operatorname{Re}\varphi(\Pi_Cx)>
s\ge\operatorname{Re}\varphi(\pi(c)x)$ for all $c$; but
$\operatorname{Re}\varphi(\Pi_Cx)=\operatorname{Re}m(u_{x,\varphi})\le s$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:ultra}}{Theorem 1.2}}
Let $\pi$ be a representation of $G_\U$ on a reflexive space $E$, and take
$\rho_1$ and $K$ from \Cref{lem:localbound}.  For each integer $D\ge2$ with
$1/D<\rho_1$ let $H^{(D)}$, $N_\pm^{(D)}$, $C_\pm^{(D)}$ and $M_\pm^{(D)}$ be
the groups above.  They lie in the closed ball of radius $1/D$, so $\pi$ is
bounded by $K$ on them.  We check the hypotheses of \Cref{prop:fixed}: (i)
holds by \Cref{lem:genultra}; (ii) by \Cref{lem:meanproj}, applied to
$H^{(D)}$ and $C_\pm^{(D)}$; (iii) because bounded sets in $E$ are relatively
weakly compact; and (iv) by \Cref{lem:packing}, since
$d(n_\pm(Y),1)=\rk(Y)$.  So $E^{H^{(D)}}\subseteq E^{G_\U}$.  For $v\in E$,
\eqref{eq:proj} gives $\Pi_{H^{(D)}}v\in E^{G_\U}$ and
\[
  \|\Pi_{H^{(D)}}v-v\|\le\sup\{\|\pi(g)v-v\|:d(g,1)\le1/D\},
\]
which tends to $0$ as $D\to\infty$.  Since $E^{G_\U}$ is closed, $v\in
E^{G_\U}$.  \qed

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\enlargethispage{3\baselineskip}

\end{document}